\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered,pdfencoding=auto]{hyperref}
\newcommand{\Authors}{Bi Lun, Bohan Zhao, Weidi Zhao}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\F}{\mathbb{F}}

\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\N}{\operatorname{N}}
\newcommand{\eps}{\varepsilon}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\front}[3]{%

\pagestyle{myheadings}\markright{\small\itshape #2}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries #3\par}
\vskip 12pt
{\large Bi Lun\qquad Bohan Zhao\qquad Weidi Zhao}
\end{center}}
\newcommand{\OO}{\mathcal O}
\newcommand{\pideal}{\mathfrak p}
\newcommand{\avg}{\mathbb E}

\hypersetup{pdftitle={Local conditions and 3-ranks in a family of quadratic fields},pdfauthor={\Authors},pdfsubject={Number theory}}
\begin{document}
\front{Local conditions and 3-ranks in a family of quadratic fields}
{Local conditions and 3-ranks in a family of quadratic fields}
{Local conditions and $3$-ranks in a family\\[3pt]of quadratic fields}
\begin{abstract}
For every positive exponent coprime to six we give explicit
counterexamples to two assertions of Chakraborty and Hoque. The same
base $409$ works throughout. We characterize the distinct fields in
the parametrization by two local maps and a prime divisor condition,
and prove that the imaginary $3$-rank exceeds the real $3$-rank by
one on this image. Using the second moments for both signs stated in
Bhargava's preprint, we obtain a lower proportion of $9/10$ for
simultaneous failure among distinct fields in the image. A separate
construction produces two independent ideal classes of order $6n$.
\end{abstract}

\section{The two assertions}

Fix $n\ge1$ with $\gcd(n,6)=1$. Call a pair $(k,\ell)$ admissible if
\begin{equation}\label{adm}
 k,\ell>0\ \text{odd},\quad k\equiv4,\quad\ell\equiv2\pmod {135},
 \quad(k,\ell)=1,\quad \ell<2k^{3n}.
\end{equation}
Write $W=\ell(2k^{3n}-\ell)=dy^2$ with $d$ squarefree, and set
\[
 K=\Q(\sqrt{-d}),\qquad F=\Q(\sqrt{3d}),\qquad
 r(L)=\dim_{\F_3}\Cl(L)[3],\qquad h(L)=|\Cl(L)|.
\]
Class groups are ordinary throughout. The assertions at issue are
$r(K)\ge2$ and $3\mid h(F)$, respectively, in
\cite[Theorem 1.1 and Proposition 2.1]{CH}.

\begin{theorem}\label{counter}
Each allowed exponent admits a counterexample with $k=409$.
One may take $d=517$ if $n\equiv1\pmod6$, and $d=473$ if
$n\equiv5\pmod6$. In each case $h(K)=12$, $h(F)=4$, so
$r(K)=1$ and $r(F)=0$. For each fixed $n$, infinitely many admissible
pairs give that same $d$.
\end{theorem}
These constructions use just two pairs of fields. To count different
fields, write $S_n$ for the set of $d$ arising from \eqref{adm} and set
\[
 D_n=\{d>0:\ d\text{ squarefree},\ d\equiv1\pmod4,\ d\equiv n\pmod3,\
 (d/5)=-1\}.
\]
Here $(d/p)$ is the Legendre symbol. For $d\in D_n$ put
$s=\sqrt{-d}$, $\OO=\Z[s]$, $V=\Cl(K)[3]$. Represent a class
in $V$ by an integral ideal $J$ prime to $30$, and write $J^3=(\alpha)$.
With $m_3=9$, $m_5=5$, define
\begin{equation}\label{maps}
 A_p=(\OO/m_p\OO)^\times/(\Z/m_p\Z)^\times,\qquad
 \phi_p:V\longrightarrow A_p/A_p^3,\quad [J]\longmapsto[\alpha]
 \quad (p=3,5).
\end{equation}

\begin{theorem}\label{image}
One has $S_n\subseteq D_n$. An integer $d\in D_n$ belongs to $S_n$
if and only if it has a prime divisor congruent to $2$ modulo $3$ and
both maps in \eqref{maps} are nonzero. For $d\in S_n$,
$r(K)=r(F)+1$. Thus the two assertions hold or fail together.
\end{theorem}

Write $B_n=\{d\in S_n:r(K)=1\}$ and $L(X)=L\cap[X,2X]$
for any set $L$ of positive integers. Each squarefree $d$ is counted once.
\begin{theorem}\label{density}
Using the two second moments in \cite[Corollary 29(i)]{Bh} and the
first-moment theorem \cite[Theorem 8(a)]{BV}, we have
\[
 \liminf_{X\to\infty}\frac{|B_n(X)|}{|D_n(X)|}\ge\frac16,\qquad
 \liminf_{X\to\infty}\frac{|B_n(X)|}{|S_n(X)|}\ge\frac9{10}.
\]
The lower and upper limits of $|S_n(X)|/|D_n(X)|$ lie in
$[5/27,2/9]$. These conclusions also hold on $[1,X]$.
\end{theorem}
Theorems~\ref{counter} and \ref{image} and the construction of independent
classes at the end of the paper do not use the second moments.
Section~\ref{mom} states the precise inputs for Theorem~\ref{density}.

\section{Two elementary class-number computations}

For $n=1$ the pair $(409,134395607)$ has
\[
 \ell=47\cdot1691^2,\qquad 2k^3-\ell=11\cdot471^2,\qquad
 W=517\cdot796461^2.
\]
The congruence issue in \cite[p.~181]{CH} persists for all allowed
exponents. In that proof $u=2\ell\equiv4\pmod{27}$ and
$v=3k^n\equiv12$ or $21\pmod{27}$ according as $n\equiv1$ or
$5\pmod6$. Hence $uv\equiv3\pmod9$ but $u\not\equiv v\pm1\pmod{27}$.
Condition (K-4.3) there fails. The class numbers below establish
that the claimed conclusions themselves can fail.

\paragraph{Imaginary fields.}
For both values of $d$, the ramified primes over $2$ and $11$
give independent elements of order two, since $2,11,22$ are nonsquares
below $d$ and hence cannot be element norms. When $d=517$,
$26+2s$ has norm $14^3$ and trace $52$. The prime above $2$ is unique
and $7$ does not divide the trace. Thus its ideal is the cube of a
nonprincipal ideal of norm $14$. When $d=473$, the norm of $16+s$
is $3^6$ and the trace is prime to $3$. Its ideal is $\pideal^6$ for
one of the two primes above $3$. The ideal $\pideal^2$ is nonprincipal,
since the only elements of norm nine are $\pm3$.
Consequently $12\mid h(K)$ in both cases.

A least-norm representative of any class has norm
$a\le\sqrt{4d/3}$. Indeed take a shortest vector $v$ of an integral
ideal $J$ in the inverse class and complete it to a basis. Reducing
the second vector along $v$ gives area at least $\sqrt3\,|v|^2/2$.
Compare with $\sqrt d\,\N J$ and use $(v)J^{-1}$.
A minimal representative is primitive, so its additive quotient is
cyclic by Smith normal form. The quotient's identity has additive
order $a$, and the quotient map is determined by a root of
$z^2\equiv-d\pmod a$. Testing $a\le26$ for $517$ and $a\le25$ for
$473$ gives the following complete lists of nonzero root counts.
\[
\begin{array}{c|l|l}
 d&a&\text{numbers of roots in order}\\ \hline
 517&1,2,7,11,13,14,22,23,26&1,1,2,1,2,2,1,2,2\\
 473&1,2,3,6,9,11,18,22&1,1,2,2,2,1,2,1
\end{array}
\]
The upper bounds are $14$ and $12$. Divisibility by $12$ gives equality
$h(K)=12$ for each field.

\paragraph{Real fields.}
Put $t=\sqrt{3d}$. Here $\OO_F=\Z[t]$ and the Minkowski bound is
$\sqrt{3d}$. The table lists all split primes below that bound and
norms of $a+bt$ in matching order.
\[
\begin{array}{c|c|c|c}
 3d&p&(a,b)&a^2-3db^2\\ \hline
 1551&5,7,13&(39,1),(33,1),(315,8)&-30,-462,-39\\
 &17,31,37&(197,5),(121,3),(79,2)&34,682,37\\
 1419&5,17,23&(33,1),(39,1),(77,2)&-330,102,253
\end{array}
\]
Each norm contains one factor of the indicated prime, with all other
prime factors ramified. Inert prime ideals are principal. The ramified
classes therefore generate in both cases.

For $3d=1551$, the norm of $3190+81t$ is $-11$. Using $(t)$ as well
leaves only the classes above $2,3$. The putative norms $2,6,-3$
are nonsquares modulo $11$, and $-2,-6$ are nonsquares modulo $47$.
The norm form modulo $8$ is $a^2+b^2$, excluding $3$.
For $3d=1419$, the norm of $113+3t$ is $-2$. Using $(t)$ leaves the
classes above $3,11$. Norms $3,-3,11,-11,33,-33$ are impossible modulo
$8,11,3,43,43,8$, respectively. Thus the two remaining ramified
classes in each case are independent and $h(F)=4$.

\paragraph{All exponents.}
Set $k_0=409$ and choose the row indexed by $n$.
\[
\begin{array}{c|r|r|r}
 n\bmod6&d&x_0&y_0\\ \hline
 1&517&-65977678&796461\\
 5&473&-65956168&836277
\end{array}
\]
In each row $\xi_0=x_0+y_0s$ has norm $k_0^6$. In the second,
$k_0^3-x_0=473\cdot533^2$ and $k_0^3+x_0=1569^2$.
Define
\[
 x_n+y_ns=\xi_0^n,\qquad \ell_n=k_0^{3n}-x_n .
\]
Modulo $2$ we have $\xi_0^n\equiv s$, giving $y_n$ odd, $x_n$ even
and $|x_n|<k_0^{3n}$. Modulo $5$ the trace and norm give
$\xi_0^2+\xi_0+1=0$. Since $3\nmid n$, $x_n\equiv2$ and
$\ell_n\equiv-1-2\equiv2\pmod5$.
Write $a=(x_0+1)/9$. Since $3\parallel y_0$, the binomial theorem gives
\[
 x_n\equiv-1+9\left(na+d\binom n2\right)\equiv-1+9n\pmod{27}.
\]
Indeed $(a,d,n)$ modulo three is $(1,1,1)$ or $(0,2,2)$.
Also $k_0^{3n}\equiv1+9n\pmod{27}$.
Finally $\xi_0^2-2x_0\xi_0+k_0^6=0$ gives
$x_n\equiv(2x_0)^{n-1}x_0\pmod{k_0}$, a unit in both cases.
This proves \eqref{adm} and $W=dy_n^2$.

For each integer $j\ge1$ set
\[
 v=270k_0dj,\quad k=k_0(1+dv^2),\quad
 x+ys=\xi_0^n(1+vs)^{6n},\quad\ell=k^{3n}-x.
\]
The norm is $k^{6n}$ and the residues modulo $270$ persist. At primes
dividing $k_0$ the real part is unchanged modulo the prime. At
$p\mid1+dv^2$, we have $(vs)^2\equiv1\pmod p$, whence
$(1+vs)^{6n}\equiv2^{6n-1}(1+vs)$. If $p\mid x$, then
$x_n\equiv dvy_n\pmod p$, giving $p\mid k_0^{6n}$, impossible.
These distinct pairs prove Theorem~\ref{counter}.

\section{Which fields occur?}

The maps \eqref{maps} are well defined. A multiplier in $J^{-1}$
generating that module locally at the primes over $30$ can be chosen by
the Chinese remainder theorem, giving the required ideal representative.
Changing representatives changes the generator by a local cube and a
global unit, and $\OO^\times=\{\pm1\}$.

The quotient by scalar units modulo $p^a$ identifies with the norm-one
group by $u\mapsto u/\bar u$ for $p=3,5$. Its kernel consists of
scalars and the norm is surjective. This follows first over the residue
algebra, split or unramified quadratic, then by multiplying a lift by
$1+p^i b$ with scalar $b$, changing its norm by a factor
$1+2p^i b$ modulo $p^{i+1}$. At $5$ the norm-one group is cyclic of
order six. At $9$ it has order twelve or six, with kernel of order
three on reduction modulo $3$. Each norm-one residue modulo $3$ has
exactly one cube lift modulo $9$. Thus both targets in \eqref{maps}
have order three.

\paragraph{Necessity.}
Write $A=k^{3n}$ and $x=A-\ell$. We have $A\equiv1+9n\pmod{27}$,
so $dy^2=W\equiv9n\pmod{27}$, $3\parallel y$ and $d\equiv n\pmod3$.
Also $W\equiv1\pmod4$ and $W\equiv2\pmod5$. The factors
$\ell,2A-\ell$ are coprime. Since $\ell\equiv2\pmod3$, one of its
prime factors is $2$ modulo $3$ and has odd multiplicity.
The norm $k^{6n}$ of $\xi=x+ys$ is coprime to the trace $2x$.
Unique ideal factorization gives $(\xi)=I^{6n}$ with $\N I=k$.
For $[I^{2n}]$ the image is represented by $\xi/\bar\xi$ in the
norm-one description. This is $1$ modulo $3$ but not modulo $9$.
At $5$, both coordinates are nonzero, so the quotient is neither
$1$ nor $-1$. Both images are nontrivial.

\paragraph{Sufficiency.}
Two proper subspaces cannot cover $V$. Choose $J$ with both images
nontrivial and write $j=\N J$, $J^3=(\alpha)$, $\N\alpha=j^3$.
If $d\equiv1\pmod3$, take a prime $e\mid d$ with $e\equiv2\pmod3$.
Otherwise put $e=1$. Let $\pideal_i$ denote the ramified prime over
$i$ when $i=2$ or $e>1$, with $\pideal_1=\OO$. Set
\[
 T=\pideal_2\pideal_e J,\qquad t=\N T=2ej,\qquad
 T^6=((2e)^3\alpha^2).
\]
For $\gamma\in T^{-1}$, let $I=\gamma T$ and put
\[
 k=t\gamma\bar\gamma,\qquad
 \xi=(2e)^3\alpha^2\gamma^6,\qquad
 z=\frac{\xi}{k^3}=\frac{\alpha}{\bar\alpha}
                    \left(\frac{\gamma}{\bar\gamma}\right)^3.
\]
We will take $x+ys=(\epsilon\xi)^n$ for a sign $\epsilon$ and set
$\ell=k^{3n}-x$.

At $5$ and $3$ choose $\gamma$ of norm $4/t$ modulo $5$ and $27$,
respectively. At $5$ choose $\epsilon$ so that $\epsilon z$ has order
six. Then $(\epsilon z)^n$ has real part $1/2$ modulo $5$, giving
$x\equiv k^{3n}-2\pmod5$ since $k^{3n}\equiv-1$.

If the norm-one group modulo $p$ has order $h$, then for a unit $a$
one has $(a/\bar a)^{h/2}=(\N a/p)$ by the finite-field formula or
the split components. Thus $z^{h/2}=(2e/p)$ for $p=3,5$.
When $d\equiv1\pmod3$, $h=4$ at $3$ and $z\equiv\pm1$ there.
Multiplying $\gamma$ by a norm-one lift of an element of order four
reverses this sign. When $d\equiv2\pmod3$, we have $h=2$, $e=1$
and $z\equiv-1\pmod3$. At $5$, $z^3=(2/5)=-1$ in this case, so
$\epsilon=1$. We may therefore take $\epsilon z\equiv-1\pmod3$.

Write $(\epsilon z)^n\equiv a+bs\pmod{27}$. This is a noncube modulo
$9$ and is $-1$ modulo $3$, so $3\parallel b$. The norm equation
gives $a\equiv-1+9d/2\equiv-1+18n\pmod{27}$.
Multiplying by $1+9n$ gives $x\equiv k^{3n}-2\pmod{27}$.

At $2$ let $\gamma$ generate $T^{-1}$ locally. Thus $k$ is odd.
The local generator $\pi=1+s$ of $\pideal_2$ satisfies
$\pi^2/2=(1-d)/2+s\equiv s\pmod2$.
Since $\pi\gamma$ is a unit and every unit modulo $2$ has square one,
$\xi\equiv s\pmod2$. Consequently $x$ is even.

In a basis of $T^{-1}$ all these choices prescribe one coordinate class
modulo $270$ whose coordinates have no common factor with $270$.
Choose a coprime lift $(u,v)$ by fixing $v\ne0$ and imposing
$u\equiv1$ at each prime dividing $v$ but not $270$.
Complete this vector to a unimodular basis with second vector $(u',v')$.
All pairs
\[
 (u,v)+270l(u',v'),\qquad l\in\Z,
\]
are primitive. At each prime $p\mid d$, the condition
$\gamma\in\pideal_p T^{-1}$ cuts out a line through zero modulo $p$.
The displayed affine line misses zero, hence has at most one
forbidden residue. Avoid these residues by the Chinese remainder theorem.

The ideal $I$ is now primitive and prime to $2d$, so $(I,\bar I)=1$.
A prime dividing $k$ and $x$ would also divide $y$ and contradict
this coprimality. Moreover $y\ne0$ by the condition at $3$.
Thus \eqref{adm} holds and $W=dy^2$. The same $I,k,\epsilon$ work for
all positive exponents in the given class modulo six.

\section{Reflection on the whole candidate set}

\begin{lemma}\label{reflect}
For every $d\in D_n$ one has $|\ker\phi_3|=|\Cl(F)[3]|$.
\end{lemma}
\begin{proof}
We use the Hilbert class field theorem and Kummer theory
\cite{CFT,FT}. First, $\phi_3([J])=1$ precisely when $\alpha$ is a
local cube at all places above $3$. Indeed, if $\alpha$ is a scalar
unit times a cube modulo $9$, taking norms shows that the square of the
scalar, and therefore the scalar itself, is a cube. Every element of
$1+9(\OO\otimes\Z_3)$ is a cube, since
$(1+3z)^3=1+9(z+3z^2+3z^3)$ and Hensel's lemma applies. The converse
follows by reduction.

Let $L=K(\zeta_3)=KF$ and let $\chi_K,\chi_F,\chi_0$ be the quadratic
characters of $K,F,\Q(\zeta_3)$, respectively.
By ideal factorization and the unit group, the classes of $\alpha$ in
$K^\times/K^{\times3}$ with valuations divisible by three correspond
exactly to $V$. Restriction to $L$ is injective since the norm back
gives the square map. The action on these classes is $\chi_K$, since
$\alpha\bar\alpha=j^3$.

A line in $\ker\phi_3$ gives $M=L(\sqrt[3]{\alpha})$.
Primes above $3$ split over $L$. At other finite places we may divide
by a cube to get a unit with separable cubic equation modulo the prime,
so there is no ramification. The radical line is stable over $\Q$.
The Kummer pairing gives the action $\chi_0\chi_K=\chi_F$ on
$\Gal(M/L)$. Hence $\Gal(M/F)$ has order six with central subgroup
of order three and is cyclic. Its unique cubic subextension $E/F$
is unramified, since inertia has order at most two in $M/F$ and the
real places remain real in the odd-degree Galois extension.

Conversely, for any unramified cyclic cubic $E/F$, conjugation acts
by inversion under the Artin map, as the product of an ideal with its
conjugate is principal. Thus $E/\Q$ is Galois. The radical line of
$EL/L$ has character $\chi_0\chi_F=\chi_K$ and descends to $K$.
Indeed it is fixed by $\Gal(L/K)$ and taking the norm then restricting
squares the class. A representative $\alpha\in K^\times$ has all
valuations divisible by three in $L$, hence in $K$. The ramified prime
over $3$ in $F$ has class of order at most two and splits in $E$.
Thus $\alpha$ is a local cube over $3$ in $L$, and by local norms
also in $K$. These inverse constructions identify the lines in the
kernel with the $(|\Cl(F)[3]|-1)/2$ unramified cyclic cubic extensions.
\end{proof}
On $S_n$ the kernel has index three in $V$. This finishes the proof of
Theorem~\ref{image}.

\section{Counting the failures}\label{mom}

Average over $D_n(X)$ and denote the mean by $\avg$. The two allowed
residue classes modulo $60$ are coprime to $60$.
By squarefree inclusion-exclusion the cardinality is asymptotic to
$(2/60)\prod_{p>5}(1-p^{-2})X$. Write
\[
 A=|V|,\quad B=|\ker\phi_3|,\quad C=|\ker\phi_5|,\quad
 Z=|\ker\phi_3\cap\ker\phi_5|,\quad G=A-B-C+Z .
\]
Thus $G$ counts classes with both images nonzero.

\begin{lemma}
The means of $A,B,C,Z,G$ tend respectively to
$2,4/3,4/3,10/9,4/9$.
\end{lemma}
\begin{proof}
For $f=1,9,5,45$ let $\OO_f=\Z+f\OO$ and let $I_f$ be its group of
invertible fractional ideals. Set $U_f=\prod_{p\mid f}A_p$.
Extension gives an exact sequence
\[
 1\longrightarrow U_f\longrightarrow I_f\longrightarrow I_1
 \longrightarrow1.
\]
Indeed invertible ideals are specified by principal local lattices,
equal to the unit lattice almost everywhere. They are recovered by
intersection with $K$ using the Chinese remainder theorem, also for
the inverses. A lift is obtained by retaining the local generators, and
at $p\mid f$ the kernel is the quotient of the local unit groups,
namely $A_p$. The global unit groups agree, so the class group
sequence has the same kernel. Taking cubes gives
\[
 1\longrightarrow U_f[3]\longrightarrow\Cl(\OO_f)[3]\longrightarrow
 V\xrightarrow{\partial} U_f/U_f^3 .
\]
For $J$ prime to $f$, cube the lift and divide by $(\alpha)$.
The components at $p\mid f$ have generators $\alpha^{-1}$, so the
kernel of $\partial$ is the corresponding intersection in \eqref{maps}.
Also $I_1$ is torsion-free, giving $|I_f[3]|=|U_f[3]|=3^{\omega(f)}$.
Consequently
\[
 |\Cl(\OO_f)[3]|-|I_f[3]|=
 3^{\omega(f)}\left(\left|\bigcap_{p\mid f}\ker\phi_p\right|-1\right),
\]
where the empty intersection is $V$.
These imaginary orders have discriminant $-4df^2$. At $2$ we prescribe
maximality with field discriminant valuation two, at $3,5$ the unramified
splitting types and conductor exponents, and elsewhere maximality.
These are precisely the conditions here for each $f$. By
\cite[Theorem 8(a)]{BV}, the mean of the left side tends to one.
The four choices of conductor give the asserted limits. Cumulative
means give the same limits on dyadic intervals by subtraction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{density}]
We use the following external input from the preprint
\cite[Corollary 29(i)]{Bh} for fixed positive-density congruence
families of fundamental discriminants. In our notation it is
\[
 \avg A^2\longrightarrow6,\qquad \avg B^2\longrightarrow22/9 .
\]
Indeed Lemma~\ref{reflect} holds on all of $D_n$. If $R$ is the set of
allowed residues modulo $60$, then the discriminants $-4d$ and $12d$
are exactly the negative fundamental discriminants in $-4R$ modulo
$240$ and the positive ones in $12R$ modulo $720$, respectively.
Scale the endpoints accordingly.

Set $P(t)=(t-1)(t-3)$ and $Q=P(A)-P(B)$. The two means of $P$
tend to $1$ and $1/9$, so $\avg Q\to8/9$. Either $B=A$ and
$G=Q=0$, or $B=A/3$ and $Q=8A(A-3)/9\ge0$.
When $G>0$ and $A\ge9$, we have $Q\ge48$ and $G\le2A/3\le Q/8$.
At $A=3$ the only possible values of $G$ are zero and two. Thus
\[
 2\,\mathbf1_{\{A=3,\,G>0\}}\ge G-Q/8 .
\]
The lower proportion with $A=3,G>0$ is at least
$(4/9-(8/9)/8)/2=1/6$.

Integers with no prime divisor $2$ modulo $3$ have density zero.
Indeed avoiding finitely many such primes has density
$\prod(1-1/p)$, which tends to zero by divergence of their reciprocal
sum. This also follows by taking logarithms of
$\zeta(s)/L(s,\chi_{-3})$ as $s\downarrow1$.
Thus $G>0$ differs from membership in $S_n$ on a set of relative
density zero in $D_n$. On $S_n\setminus B_n$, $Q\ge48$, giving
upper proportion at most $(8/9)/48=1/54$ in $D_n$. The lower
proportion of failures in the image is at least
$(1/6)/(1/6+1/54)=9/10$.

Finally,
\[
 2\,\mathbf1_{\{G>0\}}\le G\le 2\,\mathbf1_{\{G>0\}}+Q/12.
\]
The lower bound pairs a vector with its negative. For the upper bound
when $G>0$ and $A\ge9$, subtract $2A/3$ from $2+Q/12$ to get
$2(A-3)(A-9)/27\ge0$. Taking means gives the two bounds on the
image. All calculations apply also on $[1,X]$.
\end{proof}

\section{Size of a representative}

\begin{proposition}\label{size}
Given $\eta>0$, for all sufficiently large $X$, all but at most $\eta X$
integers $d\in S_n(X)$ have a representative with
$C_\eta^{-1}\sqrt d\le k\le C_\eta\sqrt d$.
\end{proposition}
\begin{proof}
For fixed $M>0$ and integer $q\ge1$, the number of $d\in D_n(X)$
admitting a primitive integral ideal $R$ with
$\ord[R]=3$, $b=\N R\le M\sqrt X$ and $(b,d)=q$ is
\begin{equation}\label{small}
 O(MX/q^2)
\end{equation}
with absolute constant once $X$ is sufficiently large in terms of $M$.
To see this, write $b=qB$ and $R^3=(x+ys)$. Then
$x^2+dy^2=b^3$ and $y\ne0$, since otherwise $R=\bar R$.
Each prime dividing $q$ ramifies and occurs just once in $b$ by
primitivity. Successively $p\mid x$, $p\mid y$, $p^2\mid x$ at
such a prime. Thus $x=q^2u$, $y=qv$, with
\[
 qu^2+(d/q)v^2=B^3,\qquad (v,q)=1,\qquad (v,B)\mid2 .
\]
Indeed an odd prime dividing $B$ splits and cannot divide both $x,y$.
Also $4\nmid b$. Choose $v>0$. On $H\le B<2H$ we have
\[
 v\ll V_0=\sqrt q H^{3/2}/\sqrt X,\quad
 qu^2\equiv B^3\pmod{v^2},\quad
 0\le B^{3/2}/\sqrt q-|u|\ll Xv^2/(q^{3/2}H^{3/2}).
\]
If both $v,B$ are even, then $2\parallel v$ by the norm equation
at $2$, and we count only modulo $(v/2)^2$.
Write $v'=v/2$ in this case, $v'=v$ otherwise. For each choice,
the root count modulo $(v')^2$, set to zero for $(B,v')>1$, has
period at most $8v'$ in $B$ and mean at most four. Each odd prime
$p\mid v'$ contributes $1+(qB/p)$ for $p\nmid B$ by lifting,
and the factor at $2$ is at most four and depends only on $B$ modulo
eight. The assertion follows by the Chinese remainder theorem.
As $v/H\ll\sqrt{qH/X}\ll\sqrt M X^{-1/4}$, the sum over $B$ costs
$O(H)$ for each $v$. Each $u$ determines $d$. This gives a bound
\[
 \ll V_0H\left(1+\frac{X}{q^{3/2}H^{3/2}}\right)
 =\frac{\sqrt q H^{5/2}}{\sqrt X}+\frac{H\sqrt X}{q}.
\]
The first term is at most $M^{3/2}X^{-1/4}$ times the second.
Dyadic summation to $M\sqrt X/q$ proves \eqref{small}.

Choose $E_0$ large enough that the prime divisor condition allows
$e\le E_0$ outside at most $\eta X/4$ exceptions, using the divergent
prime sum above. Sum \eqref{small} over $q$ with $M=c$ sufficiently
small. Outside another $\eta X/4$ exceptions every nontrivial class
of $V$ has minimum norm at least $c\sqrt X$, since a minimal
representative is primitive. Multiplying by $\pideal_2\pideal_e$
gives a lower bound $c\sqrt X/(2E_0)$ for the minimum in $[T]$.

The lattice $\sqrt t\,T^{-1}$ has area $\sqrt d$ and squared lengths
$\N(\gamma T)$. Reducing a basis as in Section 2 now gives both lengths
$\ll_\eta X^{1/4}$. In the corresponding coordinates the initial vector
and its unimodular complement in Section 3 can be chosen absolutely
bounded, as the modulus is fixed. First avoid only the primes dividing
$d$ up to a large $W_0>2E_0$. Outside another $\eta X/4$ exceptions
their number $r$ is $O_\eta(1+\log\log W_0)$ by the prime harmonic
sum and Markov's inequality. Inclusion-exclusion leaves at least
$2\cdot4^r2^{-r}-2^r>0$ admissible choices in $1\le l\le2\cdot4^r$.
Thus $k\ll_\eta(\log W_0)^{C(\eta)}\sqrt X$.

If $p>W_0$ still divides $(k,d)$, multiply $I$ by
$\pideal_2\pideal_e$ and remove rational content. This gives a primitive
representative of $[J]$ whose norm is still divisible by $p$, since
$p\nmid2e$ and $I$ was primitive. Summing \eqref{small} over $q>W_0$
bounds the exceptions by $O_\eta((\log W_0)^{C(\eta)}X/W_0)$.
Choose $W_0$ large, then $X$ large, to put these within the last
$\eta X/4$ allowance. The other choices satisfy all the conditions.
\end{proof}

With the inputs of Theorem~\ref{density}, restricting to $k\le T$
still gives $\gg T^2$ distinct $d\in B_n$. Indeed choose $\eta$
smaller than the eventual linear lower bound coefficient for $|B_n(X)|$
and take $X=T^2/(2C_\eta^2)$ in Proposition~\ref{size}.

\section{A subfamily with two independent classes}

Some members of the image do satisfy both assertions. Write $m=6n$,
take $v=62$ if $n\equiv1\pmod6$ and $v=152$ otherwise, and put
$A=k^{3n}$, $B=h^{3n}$. Define
\[
 X=\frac{(v^2+1)A-(v^2-1)B}{2v},\qquad
 Z=\frac{(v^2+1)B-(v^2-1)A}{2v}.
\]
Then $X+Z=(A+B)/v$, $X-Z=v(A-B)$ and $A^2-X^2=B^2-Z^2$.

\begin{theorem}\label{ind}
Let $k,h>1$ be distinct, both $139$ modulo $270$.
Suppose $X,Z$ are even integers and $d=(A^2-X^2)/9$ is squarefree
with $d>\max(k,h)^{m-1}$. Then $\ell=A-X$ satisfies \eqref{adm},
$W=9d$, and $\Cl(K)$ contains $C_m\times C_m$.
\end{theorem}
\begin{proof}
Modulo $135$, $A$ and $B$ have common residue $64$ or $19$,
respectively for the two exponent classes. Thus
$X\equiv Z\equiv A/v\equiv A-2$. The positive odd integers
$\ell=A-X$ and $\ell'=B-Z$ divide $9d$ and are prime to three,
so they divide $d$. Also $d\equiv1\pmod4$. A prime dividing $k,X$
would differ from three and have its square dividing $d$.
The same holds for $h,Z$. Coprimality of each norm and trace gives
\[
 I^m=(X+3s),\qquad J^m=(Z+3s),\qquad \N I=k,\qquad \N J=h
\]
with each ideal prime to its conjugate.

In a relation reduce the exponents modulo $m$ to absolute values
$a,b\le m/2$, replacing ideals by conjugates as needed.
If $a+b<m$, the principal product has norm below $d$ and hence a
rational integer generator. Comparing valuations with its conjugate,
using coprimality, gives $I_1^a=\bar J_1^b$ for the chosen signs.
Therefore $k^a=h^b$. If $a>b>0$, then $(m-1)a>mb$ and
\[
 k^a\ge(9d)^{a/m}>d^{b/(m-1)}>h^b .
\]
The other strict inequality is symmetric. Equal positive exponents
contradict $k\ne h$, and a zero exponent forces both to vanish.

For $a=b=m/2$ the two half powers would represent the same class.
The ideal $I^{m/2}$ divides $(X+3s-A)$, with quotient of squarefree
norm $2\ell$ supported on ramified primes. Hence its class is the
product of the ramified classes over $2\ell$, and likewise for
$J^{m/2}$ and $2\ell'$. Equality would make the product on the
symmetric difference principal. A nontrivial proper divisor of $d$
cannot be a norm, as it is a nonsquare less than $d$. Thus
$\ell=\ell'$ or $\ell\ell'=d$. Both possibilities are excluded by
\[
 \ell-\ell'=(v-1)(B-A)\ne0,\qquad
 \ell\ell'=9\frac{v-1}{v+1}d\ne d .
\]
\end{proof}

\begin{corollary}
For $n=1$ and all sufficiently large $Y$, Theorem~\ref{ind} gives
$\gg Y^{1/3}$ distinct $d$ with $Y\le4d\le2Y$.
\end{corollary}
\begin{proof}
Take $v=62$, $T=Y^{1/6}$, and a small fixed open rectangle scaled by
$T$ with $0<k<h$ and $Y<4d<2Y$. Such a rectangle exists by
homogeneity and continuity, since $X=0$ at
$h/k=((v^2+1)/(v^2-1))^{1/3}$. Then $d>\max(k,h)^5$ for large $Y$.
Factor
\[
 36v^2d=(v^2-1)L_1L_2,\quad L_1=(v+1)h^3-(v-1)k^3,\quad
 L_2=(v+1)k^3-(v-1)h^3 .
\]
Choose $w$ large enough to exceed the prime factors of $6v(v^2-1)$.
Impose $k\equiv h\equiv4\pmod{135}$ and
$k\equiv1$, $h\equiv-1\pmod{4v^2}$. These give even integers $X,Z$,
$A^2-X^2\equiv9\pmod{27}$, and $d$ prime to $2,3,5,31$.
For the remaining primes $p\le w$ take $k\equiv h\equiv1\pmod{p^2}$.
Then $9d\equiv1-1/v^2\pmod{p^2}$ and $(v^2-1)/9=7\cdot61$.
With common modulus $M$ the initial count is asymptotic to the
unscaled area times $T^2/M^2$.

For $p>w$ the linear forms in $k^3,h^3$ are invertible as a pair
modulo $p$. Thus $p^2\mid d$ requires $p\mid k,h$ or $p^2\mid L_i$
with $p\nmid k$. The latter gives at most six classes for $h/k$
modulo $p^2$, by simplicity of the roots. For $p\le CT$, with $C$
larger than twice the coordinate bound, the cost per prime is
$O(T^2/(M^2p^2)+T/M+1)$ by counting multiples or fixing $k$.
The total is $O(T^2/(wM^2))+o_M(T^2)$ by the prime counting upper bound.
For $p>CT$, two vectors in one ratio class have determinant divisible
by $p^2$ and strictly smaller in absolute value. They lie on a line
whose primitive positive generator has height $\gg p^{2/3}$, since
its nonzero cubic value is divisible by $p^2$. The multiplier is prime
to $p$. The cost per root is $O(T/p^{2/3})$, and $p\ll T^{3/2}$.
Summing over all integers in that range costs $O(T^{3/2})$.
Fixing $w$ sufficiently large leaves $\gg T^2$ pairs.

The binary sextic $(v^2-1)L_1L_2$ has six distinct projective roots
and a real linear factor. By \cite[Lemma 2.4 and (1.10)]{SX}, the
number of nonessential representations of nonzero values of absolute
size at most $18v^2Y$ is $O_\eps(Y^{\beta+\eps})$ with
$\beta=3/(4\sqrt6+3)<1/3$. Remove these $o(T^2)$ pairs.
The remaining representations of a value lie in one orbit under the
rational automorphisms of the form. That group is finite since it
permutes the six roots and the scalar kernel is finite.
Hence $\gg T^2$ distinct values survive.
\end{proof}

\paragraph{Preparation.}
OpenAI Codex assisted with the all-exponent construction, the two-moment
estimate, the count of distinct sextic values, arithmetic checks and
preparation of the manuscript. No computational data are required for
the proofs.

\pdfbookmark[1]{References}{papers-references}


\begin{thebibliography}{9}
\bibitem{Bh} M. Bhargava, Ternary cubic forms and the second moment of
$3$-torsion in class groups of quadratic fields, preprint,
\href{https://hexagonmath.org/2612.02815v1}{Hexagon 2612.02815v1} (2026), Corollary 29(i).
\bibitem{BV} M. Bhargava and I. Varma, The mean number of $3$-torsion
elements in the class groups and ideal groups of quadratic orders,
\emph{Proc. London Math. Soc.} (3) \textbf{112} (2016), 235--266. \href{https://arxiv.org/abs/1401.5875}{arXiv:1401.5875}.
\bibitem{CH} K. Chakraborty and A. Hoque, Class groups of imaginary
quadratic fields of $3$-rank at least $2$, \emph{Ann. Univ. Sci.
Budapest. Sect. Comput.} \textbf{47} (2018), \href{https://ac.inf.elte.hu/Vol_047_2018/179_47.pdf}{179--183}.
\bibitem{CFT} J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{\emph{Class Field Theory}}, version 4.03.
\bibitem{FT} J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/FT.pdf}{\emph{Fields and Galois Theory}}, version 5.10.
\bibitem{SX} C. L. Stewart and S. Y. Xiao, On the representation of
integers by binary forms, \emph{Math. Ann.} \textbf{375} (2019),
\href{https://uwaterloo.ca/pure-mathematics/sites/default/files/uploads/documents/ontherep35.pdf}{133--163}.
\end{thebibliography}
\end{document}